\documentclass[11pt,reqno,a4paper]{amsart}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[textwidth=6.05in,textheight=8.55in,centering]{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On Ruzsa's density-one conjecture for additive complements of the primes},
 pdfauthor={Wren Aquila},pdfsubject={Additive complements of the primes and uniform small divisors}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{sharpremark}{Remark}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\rad}{rad}
\title[Ruzsa's density-one conjecture]{On Ruzsa's density-one conjecture for additive complements of the primes}
\author{Wren Aquila}
\date{Version 2, 7 December 2026 (version 1: 4 December 2026)}

\begin{document}
\begin{abstract}
Let \(B\) be a set of nonnegative integers, let \(\PP\) be the positive
primes, and let \(d\) denote natural density. We give an independent proof of Ruzsa's
Conjecture 1, first proved by Ding, Li and Zhang.
If \(d(\PP+B)=1\), then necessarily \(B(x)/\log x\to\infty\), where
\(B(x)=\#(B\cap[0,x])\).
For fixed \(A,C,\gamma>0\), let \(S\) be any set of at most \(C\log H\)
integer shifts of diameter at most \(H^A\). In every interval of \(H\)
consecutive integers, at least \(\delta H\) integers \(n\) have a prime
divisor at most \(H^\gamma\) in each \(n+s\), \(s\in S\), once \(H\)
is sufficiently large. One may take
\(\delta=\exp\{-\exp(K_\gamma(1+C))\}\).
The same positions can be required to avoid positive primes at every shift.
The proof combines a sieve on individual residue classes with a squared
M\"obius weight whose components alternate in sign with their dimension.
\end{abstract}
\maketitle

\section{Additive complements and small divisors}\label{sec:intro}

Write \(\PP\) for the positive primes. For \(E\subseteq\ZZ_{\ge0}\) put
\(E(x)=\#(E\cap[0,x])\), and write \(d(E)\) for the natural density
\(\lim_{x\to\infty}E(x)/x\) when it exists. Ruzsa takes \(B\) to be a
set of positive integers, with \(B(x)=\#(B\cap[1,x])\), and writes
\(S=\PP+B\). Allowing zero changes the counting function by at most one.
His statement on
page 270 of \cite{ruzsa} reads
\begin{quote}
\emph{Conjecture 1. If \(d(S)=1\), then necessarily
\(B(x)/\log x\to\infty\).}
\end{quote}

\begin{theorem}\label{thm:main}
Let \(B\subseteq\ZZ_{\ge0}\). If \(d(\PP+B)=1\), then
\[
                         \lim_{x\to\infty}\frac{B(x)}{\log x}=\infty .
\]
\end{theorem}

Our finite estimate concerns an arbitrary prescribed family of translates.
Put \(\diam S=\max_{s,t\in S}|s-t|\) for a nonempty finite set and
\(\diam\varnothing=0\). Divisibility of a signed integer has its usual
meaning, so every prime divides zero.
\begin{theorem}\label{thm:finite}
For each \(\gamma>0\) there is \(K_\gamma>0\) with the following
property. Given fixed \(A,C>0\), set
\(\delta=\exp\{-\exp(K_\gamma(1+C))\}\). There is
\(H_0=H_0(A,C,\gamma)\) such that for every integer \(H\ge H_0\),
every interval \(I\) of \(H\) consecutive integers, and every finite
\(S\subset\ZZ\) with
\[
                 \#S\le C\log H,\qquad \diam S\le H^A ,
\]
at least \(\delta H\) integers \(n\in I\) satisfy, for every \(s\in S\),
\[
          p\mid n+s\ \text{ for some prime }p\le H^\gamma,
          \qquad n+s\notin\PP .
\]
\end{theorem}

Taking the shifts \(-b\) with \(b\in B\cap[0,x]\) explains the link
between the two theorems. On any subsequence where \(B(x)/\log x\)
is bounded, a fixed fraction of the integers in \((x/2,x]\) then
fall outside \(\PP+B\).

After version~1 of this paper appeared on 4 December 2026, we learned
that Yuchen Ding, Huixi Li and Zihan Zhang had proved Ruzsa's
Conjecture~1 earlier \cite{dlz}. The last assertion of their
Corollary~1.1 is our Theorem~\ref{thm:main}, and the priority is theirs.
Our proof was found independently. Both proofs adapt, in the same way,
the method developed in \cite{openai} for large prime gaps. Their paper
also treats primitive linear forms with bounded slopes, the analogous
question for sums of two squares, and primes with large gaps on both
sides. Our Theorem~\ref{thm:finite} is a different finite
statement, which treats only shifts. It applies in every interval of
\(H\) consecutive integers, allows shifts of diameter up to \(H^A\),
gives a prime divisor at most \(H^\gamma\) in every translate, and has
an explicit \(\delta\).

Erd\H{o}s \cite[Theorem 1]{erdos} constructed a set of size
\(O((\log x)^2)\) whose sum with the primes contains every sufficiently
large integer. Erd\H{o}s problem 32 \cite{bloom} asks whether cofinite
coverage is possible with \(o((\log x)^2)\) or with \(O(\log x)\)
elements up to \(x\), and whether it forces
\(\liminf B(x)/\log x>1\). For density-one coverage Kolountzakis
\cite[Theorem 1]{kol} constructed a set of size \(O(\log x\log\log x)\),
improving an earlier construction of Wolke \cite{wolke}.
Ruzsa's Theorem 1(a) gives a set of size \(O_\varepsilon(\log x)\)
with \(\PP+B\) of lower density greater than \(1-\varepsilon\), for every
\(\varepsilon>0\). Part (b) gives density one with
\(B(x)=O(\omega(x)\log x)\) for each prescribed \(\omega(x)\to\infty\).
Together with Theorem~\ref{thm:main}, part (b) determines how slowly
the ratio in the conjecture can diverge.

Ruzsa's Conjecture 2 asks for the same divergence under cofinite coverage.
His Conjecture 3 asks whether density one forces
\(\limsup B(x)/\log x>1\). His Theorem 2 proves
\(\liminf B(x)/\log x\ge e^{\gamma_{\rm E}}\), where
\(\gamma_{\rm E}\) is Euler's constant, under the stronger hypothesis
\[
            x-(\PP+B)(x)\le x^{1-\log\log\log x/\log\log x}
            \qquad\text{for all sufficiently large }x .
\]
Radomskii \cite[Theorems 1.1 and 1.2]{rad} proves Conjecture 2
quantitatively by showing that every cofinite complement satisfies
\(B(x)\gg\log x\log\log x\). The result was first posted on 9 October 2026,
and we cite the revision of 1 November. He explicitly leaves Conjecture 1
outside the scope of that argument. On 3 December 2026 the Goldbach
Research task for problem 32 changed from the \(o((\log x)^2)\)
existence question to a conjunction of three assertions about cofinite
coverage. The recorded Lean formalization of Radomskii's result
refutes the \(O(\log x)\) existence conjunct \cite{desk}.
In a draft dated 2 December, Henriksson \cite[Theorem 1]{henriksson}
constructs a set of order \((\log x)^{1+\log 12/\log 23}\).
He proves that its sum with the primes contains every integer
\(n\ge4\) under the Hou--Zeng hypothesis.
These results concern representations of every sufficiently large integer.

Radomskii's earlier large-shifts lemma \cite[Lemma 3.1]{radgap}
takes \(Q=\prod_{p\le z}p\) and at most \(\eta z\) distinct shifts
\(|s|\le e^{3z}\), for an absolute \(\eta>0\) and large \(z\).
For each \(b\in\ZZ\) it gives one \(1\le t\le e^z\) such that every
\(b+Qt+s\) has a prime divisor in \((z^6,\exp(z/(\log z)^5)]\).
His treatment of the primes dividing a difference of shifts gives
the reciprocal-prime bound in \cite[Lemma 3.2]{rad}.
Theorem~\ref{thm:finite} gives a positive proportion in every
interval, uniformly over the choice of shifts. For each \(c>0\),
OpenAI \cite{openai} proved that a positive lower proportion of the
prime indices \(\nu\) satisfy \(p_{\nu+1}-p_\nu>c\log p_\nu\).
We use the square of divisor
sums of alternating dimensions from that work. Its Proposition 5.1
allows each shift to have absolute value at most \(D(\log X)^B\) for
fixed \(D>0\) and \(B\ge1\). Its Lemma 5.4 averages a singular series
over boxes of shifts, of logarithmic diameter in the application.
Here the shifts may have polynomial diameter and are specified before
the count begins. A primorial growing with \(H\) makes the collision
factors small for each fixed tuple of eligible shifts separately. We
derive the resulting divisor moments and the adjacent-dimension
cancellation below. Deleting a potentially rough coordinate before
bounding it by a square gives a count involving only divisibility.
The last section gives a congruence example at the boundary of the
logarithmic range.

\section{Conditioning on a primorial}\label{sec:classes}

Fix \(A,C,\gamma>0\). Throughout the proof of Theorem~\ref{thm:finite}
set
\begin{equation}\label{eq:param}
 L=\log H,\quad u=L/32,\quad W=\prod_{p\le u}p,\quad
 \kappa=\frac{W}{\varphi(W)},\quad h=\frac{\kappa}{L},\quad
 \rho=\min\{\gamma/2,1/32\}.
\end{equation}
Here and below \(p\) in a product or sum denotes a prime. The prime
number theorem and Mertens' product formula give, for sufficiently
large \(H\),
\[
 W=H^{1/32+o(1)}\le H^{1/16},\qquad
 \kappa\asymp\log u,\qquad h\longrightarrow0 .
\]
We also use \(\sum_{p\le u}(\log p)/p\ll\log(2u)\), by partial summation.
These classical estimates, the Euler product and the simple pole of the
Riemann zeta function at one are the prime number estimates used below
\cite{kouk}.

For \(a\bmod W\) define the set of eligible shifts and its intensity by
\[
 T_a=\{s\in S:\gcd(a+s,W)=1\},\qquad m_a=\#T_a,\qquad
 \lambda_a=h m_a .
\]
Each \(s\notin T_a\) already has a divisor \(p\le u\) in \(n+s\) for
every \(n\equiv a\bmod W\). With \(a\) uniform modulo \(W\), each shift
has eligibility probability \(\varphi(W)/W\). Consequently
\begin{equation}\label{eq:good}
             \E_a\lambda_a=\#S/L\le C,\qquad
             \#\{a\bmod W:\lambda_a\le2C\}\ge W/2 .
\end{equation}
In the second inequality we used Markov's inequality. Write
\[
             U_a f=\frac WH
                   \sum_{\substack{n\in I\\ n\equiv a\bmod W}} f(n).
\]
This positive measure has \(U_a1=1+O(W/H)\), with absolute implied
constant at most one. We shall obtain a uniform lower bound for the
mass of the desired event in every class counted in \eqref{eq:good}.

\section{Divisor moments for prescribed shifts}\label{sec:moment}

Let \(F\) on \(\RR_{\ge0}^{j}\) have a smooth compactly supported
extension to \(\RR^j\). Fix \(b_F\ge0\) such that on the orthant
\(F(v)=0\) when \(\sum_i v_i>b_F\). For shifts \(s_1,\ldots,s_j\), put
\begin{equation}\label{eq:divisor}
 D_F(n,\boldsymbol s)=
 \sum_{\substack{d_i\ge1\\d_i\mid n+s_i\ (1\le i\le j)}}
      \left(\prod_{i=1}^{j}\mu(d_i)\right)
      F\left(\frac{\log d_1}{L},\ldots,\frac{\log d_j}{L}\right).
\end{equation}
The support bounds the product of the \(d_i\) even when \(n+s_i=0\).
In dimension zero \(D_F=F\) is a scalar and \(b_F=0\).

Consider a product of factors \(D_{F_\ell}\) with fixed dimensions
\(j_\ell\). Call each occurrence of a divisor variable a slot.
Label the \(M=\sum_\ell j_\ell\) slots and partition them into
\(M_1,\ldots,M_t\) according to equality of their integer shifts.
Write \(s_1^*,\ldots,s_t^*\) for the distinct shifts. For functions of
positive dimension let
\(\mathcal DF=(-1)^j\partial_1\cdots\partial_j F\), with
\(\mathcal DF=F\) in dimension zero.

\begin{lemma}\label{lem:moment}
Suppose \(s_i^*\in T_a\) for every \(i\), and
\(WH^b\le H^{1-\xi}\) for some fixed \(\xi>0\), where
\(b=\sum_\ell b_{F_\ell}\). There is a constant \(\mathfrak c\),
depending only on the functions and the slot partition, such that
\begin{equation}\label{eq:moment}
                  U_a\prod_\ell D_{F_\ell}=h^t(\mathfrak c+o(1)).
\end{equation}
The error is uniform in the location of \(I\), the class \(a\), and the
allowed shifts. If each \(M_i\) has one or two slots, form the product
of the functions \(\mathcal DF_\ell\). In this product set a singleton
coordinate to zero. For a pair of slots identify their coordinates and
integrate over their common value in \([0,\infty)\). The result is
\(\mathfrak c\).
\end{lemma}

\begin{proof}
Expand \eqref{eq:divisor}. A nonzero selection of divisors is squarefree
in each slot and coprime to \(W\). For a given prime in the selection
the selected shifts must coincide modulo that prime. If this condition
holds at every prime, the Chinese remainder theorem prescribes one
residue modulo \(Wd\), with \(d\) the least common multiple of all slot
divisors. Its normalized count is \(1/d+O(W/H)\), with absolute error
at most \(W/H\). An incompatible selection has count zero. The product
of the slot divisors is at most \(H^b\). For \(M\ge1\) the number of
positive tuples of product at most \(Y\ge1\) is at most
\(Y(1+\log Y)^{M-1}\), by summing reciprocals in the first \(M-1\)
slots. Replacing each count by its complete density therefore costs at
most
\[
  \frac WH\,H^b(1+bL)^{M-1}\prod_\ell\norm{F_\ell}_\infty
  =O_{\boldsymbol F,M}(H^{-\xi}(1+L)^M)=o(h^t).
\]
The case \(M=0\)
follows from \(U_a1\).

To evaluate the complete sum, take a smooth compact extension
\(\Psi_\ell(v)\) of \(e^{\sum_i v_i}F_\ell(v)\) and use the convention
\[
 \widehat\Psi_\ell(y)=(2\pi)^{-j_\ell}
             \int_{\RR^{j_\ell}}\Psi_\ell(v)e^{iy\cdot v}\dd v .
\]
Inverting gives \(F_\ell(v)\) on the orthant as an integral of
\(\exp(-\sum_\alpha w_\alpha v_\alpha)\) against \(\widehat\Psi_\ell\),
where \(w_\alpha=1+iy_\alpha\). Write \(z_\alpha=w_\alpha/L\) and
\(z_E=\sum_{\alpha\in E}z_\alpha\). The Euler factor at \(p\le u\)
is one. For \(p>u\) it is
\[
 P_p=1+\frac1p
      \sum_{\substack{\varnothing\ne E\subseteq\{1,\ldots,M\}\\
                \text{shifts in }E\text{ coincide modulo }p}}
                           (-1)^{|E|}p^{-z_E}.
\]
Indeed a nonempty compatible selection at \(p\) costs exactly \(1/p\).
The product of the unsigned local sums is at most
\(\prod_p(1+(2^M-1)p^{-1-1/L})\le\zeta(1+1/L)^{2^M-1}\).
This bound justifies interchange with the Fourier integrals.
Outside \(\max_\alpha|y_\alpha|\le\sqrt L\), rapid decay gives a
contribution \(O_{N,\boldsymbol F,M}(L^{-N})\) for every fixed \(N\).

Use the comparison factors
\[
 B_p=\prod_{i=1}^t\prod_{\varnothing\ne E\subseteq M_i}
                 (1-p^{-1-z_E})^{-(-1)^{|E|}} .
\]
Let \(\Delta=\prod_{i<i'}|s_i^*-s_{i'}^*|\), with empty product one.
Put \(U=2^M-1\). For \(p\ge4U\), let \(b_p\) be the linear term of
\(B_p\), the signed sum of \(p^{-1-z_E}\) over all nonempty \(E\)
contained in some \(M_i\). Expanding \(\log(1-z)\) on \(|z|\le1/2\) gives
\(|\log B_p-b_p|\le U/p^2\) and \(|\log B_p|\le2U/p\).
The exponential series then gives \(|B_p-1-b_p|\le5U^2/p^2\)
and \(|B_p^{-1}|\le2\). When \(p\nmid\Delta\) we have \(P_p=1+b_p\).
Any additional terms when \(p\mid\Delta\) have total absolute value
at most \(U/p\). Hence, uniformly in the frequencies,
\[
       |P_p/B_p-1|\le 10U^2/p^2+(2U/p)\one_{p\mid\Delta}.
\]
The polynomial diameter enters through
\begin{equation}\label{eq:collision}
 \log\Delta\le A\binom t2 L,\qquad
 \sum_{\substack{p>u\\p\mid\Delta}}\frac1p
       \le\frac{\log\Delta}{u\log u}
       \le\frac{32 A\binom t2}{\log u}.
\end{equation}
For \(u\ge4U\) the absolute difference between
\(\prod_{p>u}(P_p/B_p)\) and one is consequently at most
\[
             \exp\left(\frac{20U^2}{u}
                  +\frac{64AU\binom t2}{\log u}\right)-1=o(1).
\]
The discriminant uses just the shifts in the fixed moment. The
collision term decays on the scale \(1/\log\log H\) for fixed
\(A,M\), which is why the threshold is taken after the dimension has
been chosen.

At \(z_\alpha=0\) the factor \(B_p\) is \((1-1/p)^t\), since the sum of
\((-1)^{|E|}\) over the nonempty subsets of a nonempty set is \(-1\).
Along the line segment from zero to \(z_E\) on our frequency box, the
change of the logarithm of each constituent factor is
\(O_M(L^{-1/2}\log p/(p-1))\). It follows that
\[
       \prod_{p\le u} B_p^{-1}
       =\kappa^t\bigl(1+O_M(L^{-1/2}\log(2u))\bigr).
\]
Over all primes, the product of the \(B_p\) equals
\(\prod_{i,E}\zeta(1+z_E)^{(-1)^{|E|}}\). The Laurent expansion
\(\zeta(1+z)=z^{-1}(1+O(|z|))\) therefore gives
\[
 \prod_p B_p=L^{-t}\bigl(1+O_M(L^{-1/2})\bigr)\mathcal K(\boldsymbol w),
 \quad
 \mathcal K(\boldsymbol w)=
        \prod_{i=1}^t\prod_{\varnothing\ne E\subseteq M_i}
                  \left(\sum_{\alpha\in E}w_\alpha\right)^{-(-1)^{|E|}} .
\]
Each denominator in \(\mathcal K\) is a product of sums with real part
at least one. The kernel grows at most polynomially in the frequencies.
Multiplying the three estimates and integrating against the rapidly
decreasing transforms proves \eqref{eq:moment}. In particular its error
is additive \(o(h^t)\), including when the integral \(\mathfrak c\)
vanishes.

A singleton contributes \(w_\alpha\), implementing a negative
derivative at zero by Fourier inversion. A pair contributes
\(w_\alpha w_\beta/(w_\alpha+w_\beta)\). Writing the reciprocal as
\(\int_0^\infty e^{-(w_\alpha+w_\beta)v}\dd v\) takes a negative
derivative in each slot and integrates the result on their diagonal.
This proves the stated evaluation.
\end{proof}

The calculation also permits a separate divisor scale \(L\to\infty\)
and primorial cutoff \(u\to\infty\). It suffices that \(h=\kappa/L\to0\),
\(\log u=o(\sqrt L)\), \(\log(2+\diam S)=o(u\log u)\), and
\(W e^{bL}(1+bL)^M/H=o(h^t)\) for the product in question.
These conditions respectively control the intensity scale, the
small-prime factors, \eqref{eq:collision}, and the residue-counting
error. Raising fixed prime exponents in \(W\) changes the progression
spacing with the small-prime Euler factors determined by its radical.

\section{A square and the deletion of a rough coordinate}\label{sec:square}

Fix one class with \(T=T_a\), \(m=\#T\), and \(\lambda=hm\le2C\).
All functions in this section are real. For a fixed integer \(k\ge0\),
take a scalar \(f_0\) and symmetric smooth functions \(f_j\) of compact
support in the open simplex
\[
           t_i>0,\qquad \textstyle\sum_i t_i<\rho,\qquad 1\le j\le k .
\]
Extend each \(f_j\) of positive dimension by zero on \(\RR^j\).
Set \(F_0=f_0\), \(f_{k+1}=F_{k+1}=0\), and put
\[
       F_j(v)=\int_{t_i\ge v_i\ (1\le i\le j)} f_j(t)\dd t,\qquad
       \mathcal T f(t)=\int_0^\infty f(t,v)\dd v .
\]
Then \(\mathcal DF_j=f_j\) on the orthant. The full cumulative integral
defines a smooth extension of \(F_j\) after multiplication by a cutoff
in each negative coordinate. For an unordered subset \(U\) of \(T\) of
size \(j\), the symmetric function gives the same \(D_{F_j}(n,U)\) in
every ordering. Define
\begin{align}
 Z(n)&=\sum_{j=0}^k\sum_{\substack{U\subseteq T\\ |U|=j}}D_{F_j}(n,U),
                                                        \label{eq:square}\\
 w(\lambda)&=\sum_{j=0}^k\frac{\lambda^j}{j!}\norm{f_j}_2^2,\qquad
 v(\lambda)=\lambda\sum_{j=0}^k\frac{\lambda^j}{j!}
                  \norm{f_j+\mathcal T f_{j+1}}_2^2 .    \label{eq:wv}
\end{align}
The norms are on their respective orthants, with the absolute value in
dimension zero. Let \(G\) be a smooth real function on \([0,\infty)\)
equal to one at zero and vanishing for \(v\ge\rho\). Write
\(c_G=\int_0^\infty|G'(v)|^2\dd v\). A specific \(G\) will be fixed in
Section~\ref{sec:profiles}. For \(s\in T\), let \(E_s(n)\) be the event
that \(n+s\) has no prime divisor at most \(H^\rho\).

\begin{lemma}\label{lem:square}
For the fixed functions and uniformly over the above classes and shift
sets, as \(H\to\infty\),
\begin{align}
 U_a Z^2&=w(\lambda)+o(1),\qquad U_a Z^4=O(1),           \label{eq:m24}\\
 U_a\left(Z^2\sum_{s\in T}\one_{E_s}\right)
                 &\le c_G v(\lambda)+o(1).                \label{eq:marked}
\end{align}
The limiting fourth-moment bound depends on \(C,\rho,k\) and the
functions. The error rates and the interval threshold may also
depend on \(A\).
\end{lemma}

\begin{proof}
In \(Z^2\), unequal subsets leave a shift in just one factor. The
singleton evaluation of Lemma~\ref{lem:moment} sets a coordinate of
\(f_j\) to zero, where \(f_j\) vanishes. Two identical subsets of size
\(j\) contribute \(h^j(\norm{f_j}_2^2+o(1))\).
In any product of up to four factors, a slot partition on \(t\)
distinct shifts has at most \(m^t\) assignments, by ordering each
subset. There are only finitely many partitions for the fixed \(k\).
Thus their additive \(o(h^t)\) errors sum to \(o(1)\), since
\(hm\le2C\). The fourth moment is bounded by the same argument using
the finite coefficient for each partition. All products used here have
total support budget at most \(4\rho\). In particular
\(WH^{4\rho}\le H^{3/16}\), leaving a fixed power in the Chinese
remainder estimate.

If \(E_s(n)\) holds, the only divisor in the \(s\)-coordinate of any
nonzero term in \eqref{eq:square} is 1. For each subset containing
\(s\), delete \(s\) and combine the term with the one on the resulting
subset. This gives a polynomial \(Z_s\) of the same form on
\(T\setminus\{s\}\) with functions
\[
    F_j^{\,*}=F_j+F_{j+1}(\,\cdot\,,0),\qquad
    \mathcal D F_j^{\,*}= f_j+\mathcal T f_{j+1}.
\]
The latter vanishes on the coordinate faces in positive dimension.
Pointwise on \(E_s\), \(Z_s(n)=Z(n)\) and \(D_G(n,s)=G(0)=1\). Hence
for every \(n\)
\begin{equation}\label{eq:delete}
                   Z(n)^2\one_{E_s(n)}\le Z_s(n)^2D_G(n,s)^2 .
\end{equation}
The right side is a square also when \(E_s(n)\) fails. The shift \(s\)
now occurs in precisely two slots, both from \(G\), and contributes
\(c_G\). Every other unmatched coordinate kills the coefficient, as
before. After summing over \(s\), there are \(m\binom{m-1}{j}\)
assignments for a matching pair of subsets of size \(j\).
For fixed \(j\le k\) the two multiplicities just encountered satisfy
\[
 h^j\binom mj=\frac{\lambda^j}{j!}+O_{C,k}(h),\qquad
 h^{j+1}m\binom{m-1}{j}=\frac{\lambda^{j+1}}{j!}+O_{C,k}(h).
\]
These follow by expanding the falling factorials, with zero
assignments for impossible subset sizes, including \(m=0\) in the
second formula. This proves \eqref{eq:m24} and \eqref{eq:marked}.
\end{proof}

\section{Choice of the test functions}\label{sec:profiles}

We give the construction underlying \cite[Proposition 4.2]{openai}
with its support and the dependence on \(C\) explicit. The aim is to
choose finitely many families in \eqref{eq:wv} such that for each
\(\lambda\in[0,2C]\) at least one family has
\(w(\lambda)-c_Gv(\lambda)>1/2\).

Let \(\beta(t)=e^{-1/t}\) for \(t>0\), and zero otherwise. Put
\[
 \theta(t)=
 \frac{\int_t^\infty\beta(v)\beta(1-v)\dd v}
      {\int_0^1\beta(v)\beta(1-v)\dd v},\qquad
 \chi(t)=\theta(3t/\rho-1),\qquad G=\chi|_{[0,\infty)} .
\]
Thus \(0\le\chi\le1\), with \(\chi=1\) up to \(\rho/3\) and
\(\chi=0\) from \(2\rho/3\) on. Set \(D_\chi=\norm{\chi'}_\infty\)
and \(\lambda_*=\min(1,1/(16c_G))\). At any center
\(0\le\lambda_0\le\lambda_*\) take the scalar \(f_0=1\) alone.
Then \(w=1\), \(v(\lambda)=\lambda\), and the margin at this center
is at least \(15/16\).

For every \(C>0\), fix the parameters
\begin{equation}\label{eq:R}
        T_0=1+C,\qquad a_\rho=64/\rho,\qquad R=e^{a_\rho T_0},
        \qquad B_*=2R,\qquad d_*=\frac{\lambda_*}{8(\log R)^2}.
\end{equation}
At a center \(\lambda_*<\lambda_0\le2C\) use the smooth nonnegative function
\[
  \phi_R(t)=\frac{(1-\theta(2t-1))\theta(t/R-1)}{t}\quad(t>0),
        \qquad \phi_R(t)=0\quad(t\le0).
\]
It is \(1/t\) on \([1,R]\), supported on \([1/2,2R]\), and bounded by
\(1/t\) there. If \(a_R=\int\phi_R\) and \(b_R=\int\phi_R^2\), then
\(\log R\le a_R\le\log(4R)\) and \(1/2\le b_R\le2\). Define
\[
 d=\frac{\lambda_0 b_R}{a_R^2},\qquad
 g(v)=\frac{\phi_R(v/d)}{\sqrt{d b_R}} .
\]
We have \(d_*\le d\le1\),
\(\int g^2=1\), \(\int g=\sqrt{\lambda_0}\), and \(g\) is supported
in \([d/2,B_*]\). The mean of the variable with density \(g^2\) is
\begin{equation}\label{eq:mean}
 \mu_g=\lambda_0\frac{\int t\phi_R(t)^2\dd t}{a_R^2}
 \le\frac{2C\log(4R)}{(\log R)^2}\le\frac{\rho}{16}.
\end{equation}
Its variance is at most \(B_*^2\). The normalization of \(g\) will make
successive dimensions cancel, while \eqref{eq:mean} keeps their mass
inside the required simplex.

One choice of a common largest degree for all the centers is
\begin{equation}\label{eq:k}
 k=\left\lceil\max\left\{16,\ 256(B_*/\rho)^2,\
      [256(1+c_G)(1+2C)(1+D_\chi)(1+B_*)]^2\right\}\right\rceil .
\end{equation}
Pad the scalar families by zero up to this degree. Put
\(r=\lfloor\sqrt k\rfloor\), \(j_0=k-r+1\), and
\(\alpha_j=\lambda_0^j/j!\) at a nonscalar center. For \(0\le j\le k\)
write \(S_j=\sum_{i=1}^j t_i\) and
\(Q_j(t)=k^{j/2}\prod_{i=1}^j g(kt_i)\), taking \(Q_0=1\). Choose
\[
 f_j(t)=\frac{(-1)^j}{\sqrt{r\alpha_j}}Q_j(t)\chi(S_j)
          \quad(j_0\le j\le k),\qquad f_j=0\quad\text{otherwise}.
\]
These are smooth symmetric functions supported strictly inside the
open simplex. Under the product density \(Q_j^2\), the mean of \(S_j\)
is \(j\mu_g/k\) and its variance is at most \(B_*^2/k\). The mean is
at distance at least \(\rho/4\) from the start of the transition of
\(\chi\). Chebyshev's inequality therefore gives
\[
     1-\norm{Q_j\chi(S_j)}_2^2\le\frac{16B_*^2}{\rho^2 k}.
\]
Averaging this bound over the \(r\) nonzero degrees gives
\(w(\lambda_0)\ge15/16\).

The integral of the last coordinate in \(Q_{j+1}\) is
\(\sqrt{\lambda_0/k}\,Q_j\). Moving the factor \(\chi\) through this
integral changes the result, relative to
\(\sqrt{\lambda_0/k}\,Q_j\chi(S_j)\), by at most
\(\sqrt{\lambda_0/k}\,D_\chi B_*/k\) in \(L^2\).
Indeed the last coordinate is at most \(B_*/k\), \(g\ge0\), and
\(\norm{Q_j}_2=1\). At an interior degree \(j_0\le j<k\), the
opposite signs and
\(\sqrt{\alpha_j/\alpha_{j+1}}\sqrt{\lambda_0/k}
 =\sqrt{(j+1)/k}\) give
\[
 \sqrt{r\alpha_j}\norm{f_j+\mathcal T f_{j+1}}_2
       \le |1-\sqrt{(j+1)/k}|+D_\chi B_*/k
       \le r/k+D_\chi B_*/k .
\]
At \(j=j_0-1\) only the integral term survives, and its scaled norm
is at most \(\sqrt{j_0/k}\). At \(j=k\) the scaled norm is at most one.
Inserting these estimates in \eqref{eq:wv} gives
\begin{equation}\label{eq:cancel}
 v(\lambda_0)\le\lambda_0
       \left\{\frac2r+\left(\frac r k+\frac{D_\chi B_*}{k}\right)^2\right\}.
\end{equation}
Here \(r\ge\sqrt k/2\) and \(D_\chi B_*\le\sqrt k\). Equation
\eqref{eq:k} yields \(c_Gv(\lambda_0)<1/8\). The two boundary degrees
account for the term \(2/r\).

For each center, its two polynomials \eqref{eq:wv} are continuous in
the argument \(\lambda\) after the functions have been fixed at that
center. The strict margin at the center gives a neighborhood on which
the margin exceeds \(1/2\). A finite subcover of \([0,2C]\) fixes all
the functions before \(H\) tends to infinity. A class may then use the
member of this finite list appropriate to its own \(\lambda_a\).
The neighborhoods may be narrow. The number needed affects the
interval threshold, while the same fourth-moment bound below works
for every choice.

\section{Removing the square and bounding the proportion}\label{sec:fourth}

Let \(E(n)\) be the event that every shift in \(T_a\) has a prime
divisor at most \(H^\rho\) in \(n+s\). Pointwise
\(\one_E\ge1-\sum_{s\in T_a}\one_{E_s}\). Choose a family from
Section~\ref{sec:profiles} for a class with \(\lambda_a\le2C\).
Lemma~\ref{lem:square} gives, uniformly for large \(H\),
\begin{equation}\label{eq:CS}
 U_a(\one_EZ^2)\ge w(\lambda_a)-c_Gv(\lambda_a)-o(1)>\tfrac13,
 \qquad
 U_a\one_E\ge\frac{1}{9\,U_a Z^4}.
\end{equation}
The last inequality is Cauchy--Schwarz for \(U_a\).
Every ineligible shift already has a divisor at most \(u\le H^\rho\).
Finiteness of the fourth moment already gives a positive fraction
in these classes. To obtain its dependence on \(C\) and \(\rho\), we
bound the fourth moment in \eqref{eq:CS}. The bounds apply to every
member of the fixed list, independently of which member a class uses.

The cutoff in Section~\ref{sec:profiles} satisfies
\begin{equation}\label{eq:gevrey}
       \norm{\chi^{(n)}}_\infty\le D_\rho^{\,n+1}(n!)^2\quad(n\ge0)
\end{equation}
for a finite \(D_\rho\ge2\). Indeed, on the complex disk of radius
\(t/2\) about a positive real \(t\), \(\Re(1/z)\ge 2/(9t)\).
Cauchy's inequality bounds \(|\beta^{(n)}(t)|\) by
\(n!(2/t)^n e^{-2/(9t)}\). Maximizing in \(t\) and using
\((n/e)^n\le n!\) gives a bound \(9^n(n!)^2\) for \(n\ge1\).
Leibniz' rule bounds the \(n\)-th derivative of
\(\beta(t)\beta(1-t)\) by \(18^n(n!)^2\), using
\(\sum_{j=0}^n\binom nj^{-1}\le n+1\).
The normalizing integral in \(\theta\) is at least \(e^{-6}/3\) by
restriction to \([1/3,2/3]\). Thus
\(\norm{\theta^{(n)}}_\infty\le D_\theta^{\,n+1}(n!)^2\) for
\(D_\theta=20+3e^6\), and \(D_\rho=(1+3/\rho)D_\theta\) works
in \eqref{eq:gevrey}.

Here are bounds retaining the dependence on the dimension. Define
\[
 \Xi=2^{11}D_\theta^{11}(10!)^2,\qquad
 P=1+3^{10}\Xi^3,\qquad G_*=2P d_*^{-11}.
\]
For \(R'\ge2\), each of the three factors in \(\phi_{R'}\), on
\([1/2,2R']\), has derivatives through order 10 bounded by \(\Xi\).
The upper cutoff supplies factors \((R')^{-1}\), and \(1/t\) costs at
most \(2^{11}10!\). Leibniz' rule gives
\(\max_{b\le10}\norm{\phi_{R'}^{(b)}}_\infty\le P\).
Since \(b_R\ge1/2\) and \(d_*\le d\le1\), all derivatives
of \(g\) through order 10 have sup norm at most \(G_*\). Set
\begin{equation}\label{eq:Pk}
 P_k=\lambda_*^{-k/2}\sqrt{k!}\,
       (2^{10}k^{11}G_*)^k D_\rho^{10k+1}((10k)!)^2 .
\end{equation}
For every chosen \(j\le k\), \(\norm{\partial^\nu f_j}_\infty\le P_k\)
whenever each coordinate order \(\nu_i\le10\). The factor
\((r\alpha_j)^{-1/2}\) is at most \(\lambda_*^{-k/2}\sqrt{k!}\).
Leibniz' rule contributes total multiplicity at most \(2^{10j}\).
The product of scaled \(g\)'s costs at most \((k^{11}G_*)^j\), and
the radial cutoff receives at most \(10j\) derivatives. This proves
the bound, also for the scalar choice. It gives an explicit finite list
if desired. On \([0,2C]\) the derivative of \(w-c_Gv\) has absolute
value at most \(L_*=P_k^2e^{2C}(1+4c_G(1+2C))\), by
\eqref{eq:wv}. Indeed \(\norm{f_j}_2\le P_k\) and
\(\norm{\mathcal T f_{j+1}}_2\le P_k\) since all supports lie in
boxes of side at most one. Divide \([0,2C]\) into
\(\max(1,\lceil16C(1+L_*)\rceil)\) equal subintervals and construct
the functions at their endpoints. The margin decreases by at most
\(1/8\) between an endpoint and any point of its subinterval.

To apply Lemma~\ref{lem:moment} with this bound, take the extension
\[
 \Psi_j(v)=\left(\prod_{i=1}^j e^{v_i}(1-\theta(v_i+1))\right)
                    \int_{t_i\ge v_i\ (1\le i\le j)} f_j(t)\dd t ,
                  \qquad v\in\RR^j .
\]
Its support is contained in \([-1,\rho]^j\), and it has the required
values on the orthant. A differentiated coordinate of the cumulative
integral evaluates a derivative of \(f_j\) of order one less. Each
undifferentiated coordinate integrates over a set of length at most
\(\rho\). Put
\[
 D_0=1+\max_{0\le b\le10}\sup_{-1\le v\le\rho}
             \left|\frac{\mathrm d^b}{\mathrm dv^b}
                       \{e^v(1-\theta(v+1))\}\right|,
 \quad I_8=(2\pi)^{-1}\int_{\RR}\frac{(1+|y|)^8}{(1+y^2)^5}\dd y .
\]
Every derivative of \(\Psi_j\) of individual orders at most 10 has
\(L^1\) norm at most \((2^{11}D_0)^j P_k\), by Leibniz' rule and the
volume of the box. Apply \(\prod_i(1-\partial_i^2)^5\) under the
Fourier transform. Its coefficients have total absolute value \(2^{5j}\),
so
\begin{equation}\label{eq:fouriernorm}
 \int_{\RR^j}|\widehat\Psi_j(y)|\prod_{i=1}^j(1+|y_i|)^8\dd y
       \le V_k,\qquad V_k=P_k[2^{16}D_0(1+I_8)]^k .
\end{equation}
For numerical bounds on these fixed one-variable quantities,
\(D_0\le1+2^{10}e\Xi\) and \(I_8\le8\), the latter by
\((1+|y|)^2\le2(1+y^2)\).

In the expansion of \(Z^4\), each shift has at most four slots,
as it occurs at most once in each subset. In its factor in
\(\mathcal K\), the numerator runs over the odd subsets of those slots.
Each slot belongs to at most four odd subsets. Each numerator sum
satisfies \(|\sum_{\alpha\in E}w_\alpha|
\le 4\prod_{\alpha\in E}(1+|y_\alpha|)\), and each denominator has
modulus at least one. There are at most \(8k\) such numerator sums,
since a group of \(d\le4\) slots has at most \(2d\) odd subsets.
In particular each slot needs exponent at most four in the Fourier
weight. Thus \eqref{eq:fouriernorm} with exponent eight bounds each
fourth-moment coefficient by \(|\mathfrak c|\le4^{8k}V_k^4\).
There are at most \((k+1)^4\) choices of dimensions and
\((4k)^{4k}\) partitions of the slots once these have been chosen.
A partition on \(t\) shifts has weighted multiplicity
\(h^t m_a^t\le (1+2C)^{4k}\). A uniform eventual upper bound for
\(U_a Z^4\) is thus
\begin{equation}\label{eq:M4}
 M_4=1+(k+1)^4(4k)^{4k}(1+2C)^{4k}4^{8k} V_k^4 .
\end{equation}
The initial 1 absorbs the summed \(o(1)\) errors for the finite list.
Only the threshold for this absorption depends on \(A\).

For clarity, an admissible constant in Theorem~\ref{thm:finite} is
\(K_\gamma=12J_\rho\), with
\[
 J_\rho=10^6(1+\rho^{-1}+a_\rho+c_G+D_\chi+\lambda_*^{-1}
                          +D_\rho+P+D_0+I_8).
\]
We record the arithmetic of this choice. Write \(J=J_\rho\).
By \eqref{eq:R} and \eqref{eq:k},
\(k\le e^{10JT_0}\), and \(d_*^{-1}\le 8J^3T_0^2\) gives
\(\log G_*\le JT_0\). Using \(n!\le n^n\) in \eqref{eq:Pk} yields
\[
  \log P_k\le400JT_0 k,\qquad \log V_k\le410JT_0 k .
\]
For the first inequality the coefficient of \(k\log k\) is at most
\(1/2+11+20\), with the remaining terms bounded by
\(k(12\log J+JT_0+60)\). The second follows from
\eqref{eq:fouriernorm}. Equation \eqref{eq:M4} now gives
\[
       \log(36M_4)\le2000JT_0 k\le \exp(11JT_0).
\]
All these comparisons use \(T_0\ge1\) and \(J\ge10^6\). In particular
\(1/(36M_4)\ge\exp\{-\exp(K_\gamma(1+C))\}\).

\begin{proof}[Completion of the proof of Theorem~\ref{thm:finite}]
Summing \eqref{eq:CS} over the at least \(W/2\) classes with
\(\lambda_a\le2C\) in \eqref{eq:good} gives at least \(H/(18M_4)\) positions
where all original shifts have a prime divisor at most \(H^\rho\).
If any such translate is itself a positive prime, it equals that
divisor. For each \(s\) and prime \(p\le H^\rho\), the equality
\(n+s=p\) specifies one \(n\). The discarded set therefore has size
at most \(\#S\,\pi(H^\rho)\le C L H^\rho=o(H)\).
Increase \(H_0(A,C,\gamma)\) so that this is at most \(H/(36M_4)\).
Since \(\rho<\gamma\), the two conclusions of
Theorem~\ref{thm:finite} hold at all remaining positions.
The fraction is independent of \(A\). The threshold is taken after
\(A,C,\gamma\), the dimensions and the finite list of functions have
been fixed. No bound for \(H_0\) is claimed. With up to \(4k\) slots the
collision term in \eqref{eq:collision} is small only when \(\log\log H\) is
large compared with \(2^{4k}k^2A\), so any threshold extracted from this
argument is of tower type in \(C\). The empty shift set satisfies the conclusion on all of \(I\).
\end{proof}

\section{Application to the sumset}\label{sec:deduce}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If \(B(x)/\log x\) does not tend to infinity, there are \(M_B>0\) and
an unbounded sequence of \(x\)'s on which \(B(x)\le M_B\log x\).
On each of these dyadic intervals use
\[
 I=(x/2,x]\cap\ZZ,\quad H=\lfloor x\rfloor-\lfloor x/2\rfloor,
 \qquad S_x=\{-b:b\in B\cap[0,x]\}.
\]
Then \(H=x/2+O(1)\), \(\diam S_x\le x\le H^2\), and
\(\#S_x\le 2(M_B+1)\log H\) for large \(x\). The same fixed
\(A=2\), \(C=2(M_B+1)\) and \(\gamma=1/32\) apply at every such height.

Take the simultaneous divisibility positions furnished by the proof of
Theorem~\ref{thm:finite}, using \(\rho=1/64\). For \(b\ge n\) the
difference \(n-b\) is negative or zero, so this \(b\) cannot
represent \(n\). In particular every \(b>x\) may be omitted. One may
discard all positions \(n=b\) and \(n=b+1\) with \(b\le x\) at a
cost of at most \(2B(x)=o(H)\). This deals explicitly with
\(n-b=0\), which is divisible by every prime, and \(n-b=1\),
which has no prime divisor. Thus a
representation would use \(b\in B\cap[0,x]\) and \(n-b=p\ge2\).
At a divisibility position the prime \(p\) would itself be at most
\(H^\rho\). Discard all \(n=b+p\) of this kind. Their number is at
most \(B(x)\pi(H^\rho)=o(H)\). If \(0\in B\), the shift \(0\) is
included in \(S_x\). For \(b=0\) the possible equality is \(n=p\le
H^\rho\), which is already excluded and in fact lies below the dyad
for large \(x\).

The bound in Section~\ref{sec:fourth} leaves at least \(\delta H\)
members of \(I\) outside \(\PP+B\), with the same \(\delta>0\) along
the sequence. Consequently the upper natural density of the
complement is at least \(\delta/2\), contradicting \(d(\PP+B)=1\).
\end{proof}

There is a relative version of the finite estimate which also treats
restricted Goldbach representations. Fix an integer \(q\ge1\) and a
class \(a_0\bmod q\). Replace \(W\) by \(W'=\operatorname{lcm}(W,q)\),
and write \(\rad(q)=\prod_{p\mid q}p\), with \(\rad(1)=1\).
For large \(H\) one has
\[
 \rad(W')=W,\qquad W'/W=q/\rad(q).
\]
Choose a lift \(a\bmod W'\) uniformly among those with
\(a\equiv a_0\bmod q\). If \(\gcd(a_0+s,q)>1\) then \(s\) is never
eligible. Otherwise, the Chinese remainder theorem gives its
eligibility probability
\(\prod_{p\le u,\ p\nmid q}(1-1/p)=q/(\varphi(q)\kappa)\).
At least half of the \(W'/q\) lifts consequently have
\(hm_a\le 2Cq/\varphi(q)\). Normalize the interval measure by \(W'/H\).
Divisors in the moments are still coprime to \(W'\), and the proof
of Lemma~\ref{lem:moment} has the identical Euler factors, with its
counting error multiplied by the fixed factor \(q/\rad(q)\). Applying
\eqref{eq:CS} with \(Cq/\varphi(q)\) in place of \(C\) gives a fixed
positive proportion of \(H/q\) positions in the specified class.
The small-prime deletion costs at most \(CLH^\rho=o(H/q)\).
This proves the relative estimate for any fixed class.

\begin{corollary}\label{cor:goldbach}
Let \(B\subseteq\PP\). If all but \(o(x)\) even positive integers up
to \(x\) admit a representation \(p+b\) with \(p\in\PP\) and \(b\in B\),
then \(B(x)/\log x\to\infty\).
\end{corollary}
\begin{proof}
A subsequence \(B(x)\le M_B\log x\) gives the same \(I,S_x,H\) as in
the proof of Theorem~\ref{thm:main}. The relative estimate with
\(q=2\), \(a_0=0\) leaves a fixed positive proportion of \(H/2\) even
integers with every translate outside \(\PP\). No \(b>x\) can
represent one of them. Their number is bounded below by a fixed
positive multiple of \(x\) along the subsequence.
\end{proof}
For every \(\omega(x)\to\infty\), Dai and Pan \cite[Theorem 1.2]{daipan}
constructed such a prime set with \(B(x)=O(\omega(x)\log x)\).
Ding, Li and Zhang \cite{dlz} deduce Corollary~\ref{cor:goldbach} from
their Corollary~1.1 applied to \(B\cup(B+1)\), whose sum with the primes
then has density one.

\section{The size of the shift set}\label{sec:sharp}

\begin{sharpremark}[Sharpness of the logarithmic scale]
Fix \(A,\gamma>0\). For every integer sequence \(D=D(H)\le H^A\)
with \(D/\log H\to\infty\), take \(S=\{1,\ldots,D\}\).
There are intervals of \(H\) consecutive integers in which only \(o(H)\)
positions have a divisor \(p\le H^\gamma\) at all these shifts.
In particular even arbitrarily slow divergence of \(D/\log H\)
precludes a common positive proportion in the divisibility assertion.
\end{sharpremark}

\begin{proof}
Put \(y=H^\gamma\), \(Q=\prod_{p\le y}p\), and
\(\eta=\varphi(Q)/Q\). At a uniform \(a\bmod Q\), let \(X(a)\)
count the \(i\in[1,D]\cap\ZZ\) with \(\gcd(a+i,Q)=1\).
The simultaneous divisibility event is \(X=0\), and
\(\E X=D\eta\asymp_\gamma D/\log H\to\infty\).
Hooley's mean-square estimate \cite[p.~345, (5)]{hooley} and
Chebyshev's inequality give
\(\Pr(X=0)\ll (D\eta)^{-1}+D^{-1}\log(2D)\).
We include a direct proof using the two-shift case of the truncation
in \cite[Lemma 5.4]{openai}.

For distinct \(i,j\), the joint survival probability divided by
\(\eta^2\) is
\[
  \prod_{p\le y}\frac{1-\nu_p(i,j)/p}{(1-1/p)^2},
 \qquad \nu_p(i,j)=\#\{i\bmod p,\,j\bmod p\}.
\]
Its mean over ordered distinct pairs in \([1,D]\) tends to one.
To verify this, truncate at \(z=(\log D)/4\) and write
\(Q_z=\prod_{p\le z}p\le D^{1/2}\) for large \(D\).
For independent uniform residues \(i,j\bmod Q_z\) the truncated
product has mean one. Indeed, after conditioning on a uniform start
\(a\bmod Q_z\), the two translates are independent uniform residues.
Replacing each sampling distribution by that on \([1,D]\cap\ZZ\)
changes the expectation by
\(O((Q_z/D)(\log z)^2)\). Each residue count differs from \(D/Q_z\)
by at most one, and Mertens' formula bounds the product in absolute
value by \(O((\log z)^2)\). Removing the diagonal costs a further
\(O((\log z)^2/D)\).

For \(z<p\le y\) the factors are positive for large \(D\).
The log of their product is bounded in absolute value, uniformly for
\(i\ne j\), by a constant times
\[
     \sum_{p>z}p^{-2}+
     \sum_{\substack{p>z\\p\mid i-j}}p^{-1}
             \ll \frac1z+\frac{\log D}{z\log z}=o(1).
\]
Here \(z<y\) eventually since \(D\le H^A\). Multiplication by
\(1+o(1)\) also preserves the zero truncated factors. It follows that
\(\E[X(X-1)]=(1+o(1))D(D-1)\eta^2\), so
\[
      \Pr(X=0)\le\frac{\Var X}{(\E X)^2}
                \le\frac1{D\eta}+o(1)\longrightarrow0 .
\]
Average the fraction of simultaneous divisibility positions in an
interval of length \(H\) over its initial residue modulo \(Q\).
By translation invariance this average is exactly \(\Pr(X=0)\).
At least one starting residue has fraction at most this average.
\end{proof}

The dependence on \(C\) is also visible in \eqref{eq:wv}. If \(d\)
is the largest degree with \(f_d\ne0\) in a fixed family, the leading
coefficients of \(w(\lambda)\) and \(v(\lambda)/\lambda\) are both
\(\norm{f_d}_2^2/d!\). Thus \(v(\lambda)/w(\lambda)\sim\lambda\) as
\(\lambda\to\infty\), and the positive margin used in \eqref{eq:CS}
requires a new choice of functions as the intensity bound grows.

\end{document}